\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage[margin=28.5mm,top=25mm,bottom=25mm,headheight=14pt,headsep=14pt,footskip=24pt]{geometry}
\definecolor{ink}{HTML}{172935}
\definecolor{accent}{HTML}{006A69}
\definecolor{slate}{HTML}{455E6A}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Rank budgets for transversal cuts of a matching},
  pdfsubject={Restricted partition rank and arithmetic tensor geometry},
  pdfauthor={Zhihe Wang},pdfkeywords={restricted partition rank, transversal cuts, tensor geometry}]{hyperref}
\usepackage{url}
\selectfont
\makeatletter
\newcommand{\paperauthor}{Zhihe Wang} % Complete after the contributors have reviewed the work.
\newcommand{\paperstatus}{Research draft}
\newcommand{\paperdate}{25 December 2026}
\def\ps@paper{\def\@oddhead{\sffamily\small\color{slate}Rank budgets for transversal cuts of a matching\hfill\paperstatus}
\def\@oddfoot{\sffamily\small\color{slate}\paperdate\hfill\thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\def\ps@first{\def\@oddhead{}\def\@oddfoot{\sffamily\small\color{slate}\paperdate\hfill\thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.1ex plus -.5ex minus -.2ex}{1.1ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.4ex minus -.2ex}{.8ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{main}{7pt}{6pt}{\itshape}{}{\color{accent}\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cuts}{\mathcal S}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\sgnset}{\{\pm1\}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sqpos}[1]{\sqrt{\left(#1\right)_{\!+}}}
\newcommand{\price}{\mathcal P}
\newcommand{\Flow}{\mathcal F}
\newcommand{\id}{\mathbf 1}
\newcommand{\avg}{\mathop{\mathrm{avg}}}
\newcommand{\cut}[1]{\text{\ttfamily #1}}
\newcommand{\phead}[1]{\par\noindent\textbf{#1}\enspace}
\newcommand{\pbreak}{\par\newpage}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\color{accent}\MakeUppercase{\paperstatus}\hfill
TENSOR GEOMETRY}\par\vspace{4pt}
\hrule height .6pt
\vspace{15pt}
\noindent{\color{ink}\fontsize{18}{21}\selectfont\bfseries Rank budgets for transversal cuts of a matching\par}
\ifx\paperauthor\empty\else\vspace{6pt}\noindent\paperauthor\par\fi
\vspace{9pt}
\noindent\textbf{Abstract.}
Given a product of equality tensors, write it as a sum with a separate matrix-rank
bound on each cut that separates every matched pair. We give a sufficient condition
in arbitrary fixed arity. It suffices that the mean squared rank budget be at least
the sum of the squared dimension exponents. Zero budgets can be realized by
deleting the corresponding cuts. For three pairs of weights $p,p,q$ we determine
the full region with cut budgets $a,b,r,r$. This attains the known lower bound
of $2$ for three prescribed cuts of three unit pairs. We also prove an addition rule
for squared budgets on products of restricted families and derive quantitative
error bounds under dyadic modular approximation. A harmonic spectrum gives four distinct limiting fidelity curves.

\section{The problem and a first answer}
A matching with $n$ pairs has target
\[
 Y(x,y)=\prod_{j=1}^n\id\{x_j=y_j\},\qquad x_j,y_j\in[N_j(d)],
 \qquad N_j(d)=d^{w_j+o(1)},\quad w_j>0.
\]
Here $[N]=\{1,\ldots,N\}$, $n$ is fixed and $d$ tends to infinity
through integers.
A transversal cut chooses one endpoint of every pair for the rows of a matrix
and the remaining endpoints for its columns. Write $+$ for $x_j$ and $-$ for
$y_j$. Reversing all signs transposes the matrix, so take
$\cuts_n=\{\sigma\in\sgnset^n:\sigma_1=+1\}$.

For a nonempty family $\Flow\subseteq\cuts_n$, call $(a_\sigma)_{\sigma\in\Flow}$
\emph{feasible} over a fixed field if for all sufficiently large $d$ there is an exact sum
\begin{equation}\label{eq:model}
 Y=\sum_{\sigma\in\Flow}X_\sigma,\qquad
 \operatorname{rank}_{\sigma}X_\sigma\le d^{a_\sigma+o(1)},\qquad a_\sigma\ge0 .
\end{equation}
The rank counts products of a row function and a column function. Cancellation
is allowed. An exponent of zero permits subpolynomial width. We specify actual
omission by $X_\sigma=0$. Our exact constructions use integer factors and thus
work over every field.

\begin{thm}[Three out of four cuts]\label{thm:headline}
For $n=3$, $w_1=w_2=w_3=1$, omit any one of the four cuts. The least feasible
common exponent on the remaining three is $2$.
\end{thm}
\noindent The lower bound, including its optimality among simultaneous direction
tests, is due to liyunyi \cite[Theorems 1.1 and 1.4]{ell}. We give a matching
construction and determine how the answer changes with unequal budgets.
The result means $d^{2+o(1)}$ for the least common width. It makes no assertion
of an exact width $d^2$ at a prescribed finite size.

\pbreak
\section{Two inputs and a substitution}\label{sec:inputs}
\phead{Two pairs.}
For dimensions of exponents $u,v>0$ and nonnegative budgets $a,b$, write
\begin{equation}\label{eq:arc}
 \mathcal C(u,v;a,b)\ \Longleftrightarrow\
 \max(a,b)\ge u+v\quad\text{or}\quad a^2+b^2\ge 2(u^2+v^2).
\end{equation}
This is exactly the two-cut criterion of Zhu, Ren and Liu
\cite[Theorem 2.2]{zrl}, with both singly crossing weights zero.
The upper direction also follows from shifted crossing
\cite[Theorem 4.1]{euc}. Indeed, direct expansion has width $N_1N_2$.
Below both direct bounds, put $S=u^2+v^2$. One can choose
$0<A\le a^2$, $0<B\le b^2$ with $A+B=2S$, since
$a^2,b^2<(u+v)^2\le 2S$. The shift $A-S$ gives upper exponents
$\sqrt A,\sqrt B$. A zero budget in \eqref{eq:arc} forces a direct bound
on the other side, so the zero-budget term may be dropped.

We also use input widths bounded \emph{above} by
$d^{u+o(1)},d^{v+o(1)}$. Restricting larger identities at both endpoints preserves factor counts.
For clarity, the shifted identity has sizes $2^{mu+o(m)},2^{mv+o(m)}$.
For each fixed $\eta>0$, taking $m=\lceil(1+\eta)\log_2 d\rceil$ eventually
covers both widths. Let $\eta$ tend to zero in steps, increasing the
threshold for $d$ at each step. This gives $m=(1+o(1))\log_2 d$.

\phead{Simultaneous directions.}
Choose Euclidean vectors $v_j$ of lengths $w_j$. Set
\[
 h_\sigma=\norm{\sum_j\sigma_jv_j},\qquad W=\sum_j w_j,\qquad
 E=\sum_j w_j^2 .
\]
If $h_\sigma>a_\sigma$ for every allowed cut, \eqref{eq:model} is impossible
over every field \cite[Lemma 2.1 and (2.4)]{zrl}. See also the elliptope
formulation \cite[Theorem 1.1]{ell}. The endpoint positions are $\pm v_j/w_j$.
The same placement must work for all cuts. The strict margin survives the
$o(1)$ variations of the dimensions and widths. Section~\ref{sec:error}
records the quantitative version for approximation.

\phead{Substituting a factorization.}
The grouped composition in \cite[Lemma 4.2]{sra} is useful with individual
budgets. Suppose one summand on an old cut is
$F=\sum_{\ell=1}^M U_\ell(x)V_\ell(y)$, where $x,y$ are its row and column
tuples. On adjoining the pair $i,j$ we have
\begin{equation}\label{eq:sub}
 F\id\{i=j\}=\sum_{\ell,h}U_\ell(x)V_h(y)
                    \id\{\ell=h\}\id\{i=j\}.
\end{equation}
Apply a two-cut decomposition to the two indicators on the right.
A product $P(\ell,i)Q(h,j)$ becomes
$(\sum_\ell U_\ell P(\ell,i))(\sum_h V_h Q(h,j))$.
The other orientation swaps $i,j$. Thus each output product remains a
single product on the required cut. In particular the widths acquire no
extra factor of $M$. For two old summands, apply the same substitution
to both pairs of auxiliary indices. Pokutta's balanced construction
\cite[Theorem 2]{pok} also uses contraction of these indices.

\pbreak
\section{A mean-square construction in any fixed arity}
We index all $2^{n-1}$ cuts, padding excluded ones by zero. This section
uses only the upper direction of \eqref{eq:arc} and substitution.

\begin{thm}[Mean-square sufficiency]\label{thm:mean}
Assign real numbers $b_\sigma$ to the cuts in $\cuts_n$. If
\begin{equation}\label{eq:mean}
 \frac{1}{2^{n-1}}\sum_{\sigma\in\cuts_n} b_\sigma
 \ \ge\ E=\sum_{j=1}^n w_j^2 ,
\end{equation}
there is an integral decomposition of $Y$ with exponent at most
$\sqrt{b_\sigma}$ on every cut with $b_\sigma>0$ and with $X_\sigma=0$
whenever $b_\sigma\le0$.
\end{thm}

\begin{proof}
For $n=1$ use the diagonal expansion. Suppose $n\ge2$ and put $v=w_n$.
Pair the two extensions of each prefix $\tau\in\cuts_{n-1}$. Assign to it
\[
 c_\tau=\frac{b_{\tau+}+b_{\tau-}}{2}-v^2 .
\]
Averaging gives at least $E-v^2$, so induction supplies the required
decomposition on the first $n-1$ pairs. If $c_\tau\le0$, that summand is zero.
Otherwise take its factor index, of upper exponent $u=\sqrt{c_\tau}$,
and cross it with the last pair as in \eqref{eq:sub}. If both child budgets
are positive, their sum is $2(u^2+v^2)$ and \eqref{eq:arc} applies.
If one is nonpositive, the other is at least $2(u^2+v^2)\ge(u+v)^2$,
so use the direct expansion on the latter alone. This gives exactly the
required orientations and the asserted omissions.
\end{proof}

\begin{cor}[Simultaneous attainment of directional lengths]\label{cor:lengths}
For any $v_j$ of lengths $w_j$ the entire profile $a_\sigma=h_\sigma$ is
feasible with all zero-length cuts omitted. No common factor smaller than
one on the positive lengths is feasible with those omissions.
\end{cor}
\begin{proof}
The average of $\sigma_i\sigma_j$ vanishes for $i\ne j$, even with the
first sign fixed. Expanding the squared norms gives
$\avg_\sigma h_\sigma^2=E$. Apply Theorem~\ref{thm:mean}.
The same vectors strictly obstruct a common decrease on the retained cuts.
\end{proof}

\phead{Proof of Theorem~\ref{thm:headline}.}
Use three coplanar unit vectors at angles $0,120,240$ degrees.
Their sum is zero. The all-positive cut has length zero and the other
three have length two. Apply Corollary~\ref{cor:lengths}. Exchanging
endpoints moves the omitted cut to any specified position. \hfill$\square$

\phead{Range of the criterion.}
For a family of $m$ cuts this gives the common upper bound
$\sqrt{2^{n-1}E/m}$. The mean test alone need not be necessary.
For two weights $2,1$, a single budget $3$ suffices by direct expansion,
although $(3^2+0)/2<2^2+1^2$.

\pbreak
\section{Three pairs with separate rank bounds}\label{sec:three}
Let the weights be $p,p,q$, with $p,q>0$. Use the following representatives.
The first two signs coincide in $A,B$ and differ in $C,D$.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
Cut & Signs & Row variables & Column variables & Exponent & Length\\
\midrule
$A$ & $\cut{+++}$ & $x_1,x_2,x_3$ & $y_1,y_2,y_3$ & $a$ & $\norm{u+v+w}$\\
$B$ & $\cut{++-}$ & $x_1,x_2,y_3$ & $y_1,y_2,x_3$ & $b$ & $\norm{u+v-w}$\\
$C$ & $\cut{+-+}$ & $x_1,y_2,x_3$ & $y_1,x_2,y_3$ & $r$ & $\norm{u-v+w}$\\
$D$ & $\cut{+--}$ & $x_1,y_2,y_3$ & $y_1,x_2,x_3$ & $r$ & $\norm{u-v-w}$\\
\bottomrule
\end{tabular}
\end{center}
Here $u,v,w$ have lengths $p,p,q$. Write $z_+=\max(0,z)$.

\begin{thm}[Four cuts with one repeated budget]\label{thm:four}
For $a,b,r\ge0$ put
\begin{equation}\label{eq:H}
 H=H(q,a,b)=\max\left\{a-q,\ b-q,\ \sqpos{\frac{a^2+b^2}{2}-q^2}\right\}.
\end{equation}
The profile $(a,b,r,r)$ is feasible if and only if
\begin{equation}\label{eq:region}
 \boxed{\quad H\ge 2p\qquad\text{or}\qquad H^2+r^2\ge 4p^2+q^2.\quad}
\end{equation}
One can simultaneously omit every zero-budget cut.
\end{thm}

\subsection{Construction}
For $x>0$, the definition gives the exact equivalence
\begin{equation}\label{eq:cap}
 x\le H\quad\Longleftrightarrow\quad\mathcal C(x,q;a,b).
\end{equation}
Think of $x$ as the exponent on the $\cut{++}$ cut of the first two
pairs before adjoining pair three. The two terms in the maximum that
are linear in the budgets allow direct expansion.

If $H\ge2p$, put the first two pairs entirely on $\cut{++}$ at exponent
$2p$. Apply \eqref{eq:cap} and \eqref{eq:sub} to produce $A,B$ only.
If $H=0$ and the second inequality in \eqref{eq:region} holds, use the
$\cut{+-}$ cut alone at exponent $2p$ and cross with pair three at
equal budgets $r,r$. This gives just $C,D$.

In the remaining case $0<H<2p$, first use \eqref{eq:arc} on the first
two pairs at exponents
\[
 x=H,\qquad y=\sqrt{4p^2-H^2}.
\]
Cross the first summand with pair three at budgets $a,b$ by \eqref{eq:cap}.
For the second, $y^2+q^2\le r^2$, so equal budgets $r,r$ suffice.
Every use of a vanishing budget is implemented by taking the opposite
orientation alone or by deleting an entire branch.

\pbreak
\subsection{A simultaneous obstruction outside the region}
Suppose both inequalities in \eqref{eq:region} fail. Choose
\[
 H<t<\min\{2p,\sqrt{4p^2+q^2-r^2}\}.
\]
Then $a,b<t+q$ and $a^2+b^2<2(t^2+q^2)$. These strict inequalities
allow us to choose $z$ satisfying
\begin{equation}\label{eq:interval}
 \max\{-2tq,a^2-t^2-q^2\}<2tz<
 \min\{2tq,t^2+q^2-b^2\}.
\end{equation}
Indeed, comparing either left endpoint with either right endpoint gives
the three inequalities above and $tq>0$. Set
\[
 k=\sqrt{p^2-t^2/4},\qquad
 u=(t/2,k,0),\quad v=(t/2,-k,0),\quad
 w=(z,0,\sqrt{q^2-z^2}).
\]
The vectors have the required lengths. The sum $u+v$ lies on the first
axis, while $u-v$ lies on the second axis and is orthogonal to $w$.
Consequently
\begin{align*}
 h_A^2&=t^2+q^2+2tz>a^2,&
 h_B^2&=t^2+q^2-2tz>b^2,\\
 h_C^2&=h_D^2=4p^2-t^2+q^2>r^2.
\end{align*}
Section~\ref{sec:inputs} rules out this profile. This proves
Theorem~\ref{thm:four}, including its boundary since the construction
uses weak inequalities. \hfill$\square$

\subsection{Removing a cut}
Put $X_A=0$ and $b=s$. As $H(q,0,s)=(s-q)_+$ by
$(s-q)^2-(s^2/2-q^2)=(s-2q)^2/2$ for $s\ge q$, and $H=0$ for
$s\le q$, the least common exponent for $C,D$ is
\begin{equation}\label{eq:curve}
 r_{\min}(s)=
 \begin{cases}
 \sqrt{4p^2+q^2},&0\le s\le q,\\
 \sqrt{4p^2+q^2-(s-q)^2},&q<s<2p+q,\\
 0,&s\ge 2p+q.
 \end{cases}
\end{equation}
For $s\le q$ one may omit $B$ as well. For $q<s<2p+q$ take exponent
$s-q$ on the first $\cut{++}$ summand and expand its last pair directly
on $B$. At $s=2p+q$ cut $B$ alone suffices, so the left limit $q$ in
\eqref{eq:curve} differs from the attained value zero.

Setting $s=r$ gives the least common three-cut exponent
$(q+\sqrt{q^2+8p^2})/2$. For $p=q=1$ the construction first uses
$1,\sqrt3$. The first term expands directly at exponent $2$ and the
second splits into two terms at exponent $\sqrt{3+1}=2$.

\pbreak
\subsection{Allowing a fourth cut}
For unit weights a different experiment assigns $s$ to $A$ and the same
budget $r$ to all three other cuts. The exact criterion simplifies to
\begin{equation}\label{eq:except}
 \boxed{\quad s\ge3\qquad\text{or}\qquad s^2+3r^2\ge12.\quad}
\end{equation}
Sufficiency follows by direct expansion or Theorem~\ref{thm:mean}.
For necessity assume $s<3$ and $s^2+3r^2<12$. Then $r<2$ and
$s^2+r^2<10$, so $H<2$ in \eqref{eq:H} with $a=s$, $b=r$, $q=1$.
Also $(s^2+r^2)/2-1<5-r^2$ and $r-1<1<\sqrt{5-r^2}$.
For $s\ge1$ we have
$(s-1)^2+r^2<5-2s(3-s)/3\le5$, while $s<1$ gives $s-1<0$.
Thus $H^2+r^2<5$, which contradicts \eqref{eq:region}.

\begin{center}
\includegraphics[width=\linewidth]{frontiers.pdf}\par
\small\emph{Figure 1.} Least common exponent on the remaining cuts, for unit
weights. Open circles show left limits. The filled point gives the value at $s=3$.
\end{center}

\phead{An unequal-weight consequence.}
Allow just the three single-minus cuts, reversing $D$ as necessary.
Give cut $i$ budget $\lambda w_i$, where $w_1,w_2,w_3$ are arbitrary positive
weights and $L=\max_i w_i$. The least $\lambda$ is
\begin{equation}\label{eq:proportion}
 \lambda_*=\min(2,W/L).
\end{equation}
Indeed, $\lambda=2$ passes \eqref{eq:mean} and $W/L$ permits a direct cut.
If $2L\le W$, take vectors of lengths $w_i$ that close a triangle.
The single-minus lengths are $2w_i$. Otherwise point a longest vector
in one direction and the other two oppositely. The distinguished cut
has length $W$, and each other cut $i$ has length $2L-W+2w_i>2w_i$.
Both placements exclude every smaller $\lambda$.

\pbreak
\section{Products of restricted families}\label{sec:product}
Take two matchings on disjoint variables with cut families $\Flow,\mathcal G$.
Choose representatives with first sign positive in each block. The product
family consists of
\[
 (\sigma,\eta\tau),\qquad \sigma\in\Flow,\quad
 \tau\in\mathcal G,\quad \eta\in\{+1,-1\}.
\]
The construction below uses both relative orientations. For
offsets $c_\sigma\in\R$, define the directional value
\begin{equation}\label{eq:val}
 V_{\Flow}(c)=
 \max_{\norm{v_j}=w_j}\ \min_{\sigma\in\Flow}
 \left(\norm{\sum_j\sigma_jv_j}^{\,2}-c_\sigma\right).
\end{equation}
The maximum exists since $n$ vectors span at most $n$ dimensions and
the product of the corresponding spheres is compact. At a level $t$,
use squared budgets $c_\sigma+t$, omitting all nonpositive entries as
in Theorem~\ref{thm:mean}. The direction test rules out $t<V_\Flow(c)$.

Call the value \emph{attained by a decomposition} if an integral construction
exists at $t=V_\Flow(c)$ with these omissions. This always holds for one
pair, for two pairs, and for the three-pair family of Theorem~\ref{thm:four}
with equal offsets on $C,D$. To see this, replace negative squared budgets
at the value by zero. Failure of the relevant test would give a strict
directional violation even after this replacement. The constructions
drop the zero entries. With $A$ omitted, use \eqref{eq:curve} and restrict the obstruction to $B,C,D$.
For two pairs, failure of \eqref{eq:arc} gives $a,b<u+v$ and
$a^2+b^2<2(u^2+v^2)$. Choose twice the inner product strictly between
$\max(-2uv,a^2-u^2-v^2)$ and $\min(2uv,u^2+v^2-b^2)$ to violate both budgets.

\begin{thm}[Addition of levels]\label{thm:product}
Give the product cuts squared budgets
\[
 b_{\sigma,\tau,\eta}=c_\sigma+e_\tau+t .
\]
If both local directional values are attained by decompositions, the least
feasible level is exactly $V_{\Flow}(c)+V_{\mathcal G}(e)$, with nonpositive
entries omitted. At larger levels the same construction suffices.
\end{thm}
\begin{proof}
Write $x=V_\Flow(c)$, $y=V_{\mathcal G}(e)$. Put local maximizing
configurations in orthogonal subspaces. Each combined squared length
is the sum of its two local squared lengths, hence is at least
$c_\sigma+e_\tau+x+y$. This rules out $t<x+y$ on every active cut.
Conversely, for any placement choose a minimizing cut in each block.
At least one of the two relative signs gives a nonpositive cross term.
Thus the product directional value itself equals $x+y$.

For the construction, multiply the two local decompositions. A pair of
nonzero summands has factor indices of upper exponents
$\sqrt{c_\sigma+x},\sqrt{e_\tau+y}$. Apply a balanced two-cut crossing
to their two indices and substitute as in \eqref{eq:sub}. Each orientation
uses exponent at most $\sqrt{c_\sigma+e_\tau+x+y}$. Omitted local terms
contribute nothing. A nonpositive total requires an omitted local term.
\end{proof}

\pbreak
\subsection{Examples and scope}
\phead{A family with arbitrarily many pairs.}
In each of $k$ disjoint triples of unit pairs, allow exactly the three
single-minus cuts up to reversal. Permit independent reversals of the
blocks modulo one global reversal. The number of cuts is $3^k2^{k-1}$.
Each triple has zero-offset directional value $4$ by the equilateral
placement and Theorem~\ref{thm:headline}. Applying
Theorem~\ref{thm:product} repeatedly gives the sharp common exponent
\[
 2\sqrt{k}\qquad\text{on }3k\text{ pairs}.
\]
For two triples, there are $18$ allowed cuts out of $32$ and the answer
is $2\sqrt2$. For the full family the exponent is $\sqrt6$ by
\cite[Theorem 1.1]{sra}. For general weights on the full family,
orthogonal vectors in Corollary~\ref{cor:lengths} recover $\sqrt E$.

\phead{Nonconstant budgets.}
On a unit triple with four cuts, give $A$ offset $4$ and the others
offset $0$. Formula~\eqref{eq:except} gives the least level $2$, and
the proof of Theorem~\ref{thm:four} gives strict obstructions just below
this level. Take two such triples. If a product cut uses $A$ in $j$
blocks, its squared allowance is $4j+t$. The least $t$ is $4$. Thus the
three distinct width exponents at the boundary are $2,\sqrt8,\sqrt{12}$.

\phead{A finite check.}
On binary symbols let $J(i,j)=j-i$ and $\delta_{ij}=\id\{i=j\}$.
A direct check gives
\[
 \delta_{ac}\delta_{bd}=\delta_{ab}\delta_{cd}+J(a,d)J(c,b).
\]
Use $(a,b,c,d)=(x_1,x_2,y_1,y_2)$. Multiply by $\delta_{x_3y_3}$.
Put the first term on $B$, and split the second by the common value
of $x_3,y_3$, assigning $0$ to $C$ and $1$ to $D$. This gives widths
$(2,1,1)$. For two such triples use the displayed identity again on
two indices of width two. For smaller index pairs split the diagonal
entries between the two orientations according to the parity of the
index sum. The resulting six-pair identity uses $14$ nonzero terms
of rank one, as can be checked on all $2^{12}$ entries.
It illustrates substitution without providing the asymptotic estimate.

\phead{The role of cancellation.}
Over the reals suppose each summand is entrywise nonnegative. Every
summand must vanish wherever the target is zero. Each is therefore
diagonal up to permutation on its designated cut, and its rank equals
the number of its nonzero entries. The supports must cover all
$\prod_j N_j$ target ones. With $m$ cuts the least common width is
$\lceil(\prod_j N_j)/m\rceil$, attained by distributing the ones evenly.
In particular the exponent stays $W$ for fixed $m$.

\phead{Limits.}
The mean test is sufficient in general. Theorem~\ref{thm:four} uses the
equal first two weights to place $u+v$ perpendicular to $u-v$. Its proof
also uses the common budget on $C,D$. The product result requires
additive squared allowances and both relative orientations. These arguments
leave general unequal profiles and arbitrary cut families untreated.

\pbreak
\section{Approximation and arithmetic tensor geometry}\label{sec:error}
Here all logarithms are binary unless marked $\ln$. Put the endpoints
at $\pm v_j/w_j$ as in Section~\ref{sec:inputs}. Write $S$ for the set of
sites and $\Delta=\Delta(S)>0$ for the normalized mean width of their
convex hull \cite[Theorem 5.3]{euc}. Denote by $\price$ the supremum of
ordinary compatible prices on the entire ambient Euclidean space over
$\R$ or $\mathbb C$. Define
\[
 w(Y)=2\sum_j\log N_j,\qquad
 X=\sum_{\sigma\in\Flow}X_\sigma,\qquad \Lambda=w(Y)-\price(X).
\]
A wire of size $N$ and length $\ell$ costs $\ell\log N$. Any tensor on
these indices can be gathered at the origin at cost $w(Y)$, since each
index has unit distance to the origin. The excess gathering cost is zero.

\phead{A strict obstruction gives a price gap.}
For a simultaneous strict violation let $\mu=\min_{\sigma\in\Flow}
(h_\sigma-a_\sigma)>0$. For nonzero $X$ satisfying the stated width bounds,
\begin{equation}\label{eq:gap}
 \Lambda\ \ge\ (g+o(1))\log d-\Delta\log|\Flow|,
 \qquad g=\mu^2/W.
\end{equation}
Indeed, use \cite[Lemma 2.1]{zrl} with the actual weights
$\log_d N_j$ and the logarithmic ranks on nonzero summands. The bound
holds for each ordinary price, and summing $m$ terms increases the maximum
by at most $\Delta\log m$. Uniform estimates on the widths give a uniform
$o(1)$ here. Concretely, for a single cut move the two factor sites
from the origin by $\pm x$ along the direction of the signed sum.
The unit-vector inequality
$\norm{u-xz}\le1-x\langle u,z\rangle+x^2/2$ bounds the saving in units
of $\log d$ from below by
$2x(h_\sigma-a_\sigma)-Wx^2+o(1)$. Taking
$x=(h_\sigma-a_\sigma)/W$ gives the claimed coefficient.

\phead{Ordinary approximation.}
For $X\ne0$ write
$\gamma=|\langle X,Y\rangle|/(\norm X_F\norm Y_F)$.
By \cite[Corollary 7.2]{zrl}, $\gamma^2\le
|\Flow|d^{-g/\Delta+o(1)}$. Projection onto the span of $X$ shows that
$\norm{Y-X}_F^2/\norm Y_F^2\ge1-\gamma^2$. Thus no fixed error below one
is possible outside any of our sharp regions. On the feasible side the
integral construction has zero error.

\phead{Modular approximation.}
Now take real summands, integers $B\ge0$, $Q\ge1$, and require
\[
 X\in(2^{-B}\Z)^{\mathrm{entries}},\qquad
 G\in(2^Q\Z)^{\mathrm{entries}},\qquad
 \eps=\frac{\norm{Y-X-G}_F}{\norm Y_F}.
\]
Only the sum $X$ is constrained to the fine grid. The correction $G$
may vary entry by entry. We measure relative Frobenius error on the
entire table. The exact constructions satisfy these requirements for
every $B,Q$ with $G=0$. The converse uses the fixed-modulus amplification
of Feng \cite[Lemma 14.3b and Corollary 14.4]{feng}, also applied to
antipodal matchings in \cite{ell}. We keep a finite estimate explicit.

\pbreak
\subsection{A finite error bound}
\begin{prop}\label{prop:finite}
For $X\ne0$ let $k\ge1$ be an integer, $t=(1+kB/Q)^{-1}$,
$M=\log(2\mathrm e/t)$ and $A=\Lambda/\Delta-\log k$.
If $A>M$, then
\begin{equation}\label{eq:finite}
 \eps^k\ \ge\ \frac{2^{\,t(1-M/A)}-1}{3}.
\end{equation}
In particular, whenever $k(1+kB/Q)\le 2^{\Lambda/\Delta}/(4\mathrm e)$,
\begin{equation}\label{eq:finite2}
 1-\eps\ \le\ \frac1k\ln\!\left(\frac{3(1+M)}{t\ln 2}\right).
\end{equation}
\end{prop}
\begin{proof}
We may suppose $\eps<1$. Put $V=Y-G$, $L=V-X$, and set
\[
 Z_k=V^{\otimes k}-L^{\otimes k},\qquad
 G_k=Y^{\otimes k}-V^{\otimes k}.
\]
The table $Z_k$ lies on the $2^{-kB}$ grid and $G_k$ is still divisible
by $2^Q$, since $V$ is integral and congruent to $Y$. The remaining
error is $L^{\otimes k}$ of relative norm $\eps^k$. In particular $Z_k$
cannot vanish, since a multiple of $2^Q$ differs from each target one
by at least one. Group copies at each site. This keeps $\Delta$ fixed
and multiplies the target and gathering costs by $k$.

Following \cite[(14.7)--(14.8)]{feng}, telescope
\[
 Z_k=\sum_{j=0}^{k-1}V^{\otimes j}\otimes X\otimes L^{\otimes(k-1-j)}.
\]
Each nonzero term has price at most $(k-1)w(Y)+\price(X)$ by gathering
the other factors. Hence $kw(Y)-\price(Z_k)\ge\Lambda-\Delta\log k$.
Put $\alpha=\log(1+3\eps^k)$. For $\alpha<t$, modular comparison
\cite[Theorems 5.8 and 8.1]{atg}, with bit counts $kB,Q$, gives
\[
 (t-\alpha)A\le H_2(t)+tH_2(\alpha/t)\le t\log(2\mathrm e/t)=tM.
\]
Here $H_2$ denotes binary entropy and $H_2(t)\le t\log(\mathrm e/t)$.
We obtain $\alpha\ge t(1-M/A)$, also true when $\alpha\ge t$.
Inverting the logarithm proves \eqref{eq:finite}.

Under the additional condition $A\ge1+M$, so $1-M/A\ge1/(1+M)$.
Now $2^z-1\ge z\ln 2$ gives $\eps^k\ge t\ln 2/[3(1+M)]$.
Use $1-\eps\le-\ln\eps$ to obtain \eqref{eq:finite2}.
\end{proof}

For example, $\Lambda/\Delta\ge24$, $B/Q=1$ and $k=1200$ satisfy
the second test and imply $\eps>0.9906$. This is an example of a
specified price gap, independent of how that gap was obtained.

\pbreak
\subsection{Rates below a feasible boundary}
Fix width bounds for each $d$, and let $E_d$ be the infimum of the
modular error over all admissible summands and corrections. The zero
output has error one. If $X=0$, even the best correction has error at
least one, so it suffices to consider nonzero sums.

\begin{cor}\label{cor:rates}
Suppose $\Lambda\ge(g+o(1))\log d$ uniformly, with $g>0$, and
$B/Q\le C d^\gamma$ for constants $C>0$, $\gamma\ge0$. For every
$\delta>0$ with $2\delta+\gamma<g/\Delta$,
\begin{equation}\label{eq:rate}
 0\le 1-E_d=O\bigl((\log d)d^{-\delta}\bigr).
\end{equation}
If the gap is at least $g\log d-O(1)$, the same estimate holds at
$2\delta+\gamma=g/\Delta$, provided $\delta>0$.
\end{cor}
\begin{proof}
Take $k=\lfloor d^\delta\rfloor$. Then $k(1+kB/Q)=O(d^{2\delta+\gamma})$
and $2^{\Lambda/\Delta}\ge d^{g/\Delta+o(1)}$. Thus the test in
Proposition~\ref{prop:finite} holds eventually. The logarithm on the
right of \eqref{eq:finite2} is $O(\log d)$. At equality take
$k=\lfloor c d^\delta\rfloor$ with a sufficiently small fixed $c>0$.
\end{proof}

\noindent In particular, at bounded $B/Q$ every strict obstruction in this
paper forces $E_d\to1$. Consequently the sharp exact regions are unchanged
for any fixed relative error below one in this model.
For $B=0$, $t=1$ and \eqref{eq:finite2} gives the stronger
$1-E_d=O(d^{-\delta})$ for every $\delta<g/\Delta$.

\phead{The three-cut example.}
For $N_j=d$ and three widths at most $d^r$, $0\le r<2$, use the regular
hexagon in the proof of Theorem~\ref{thm:headline}. Here $\Delta=3$.
For the single-minus cut $i$, place the row and column factors at
$-xv_i,xv_i$, with $0\le x\le1$. The three distances on each side are
$1-x,\sqrt{1-x+x^2},\sqrt{1-x+x^2}$. The price before summing is at most
\[
 2\bigl[1-x+2\sqrt{1-x+x^2}+rx\bigr]\log d .
\]
Minimizing this convex expression gives
$x=\frac12(1-\sqrt3(r-1)/\sqrt{4-(r-1)^2})\in[0,1]$. Subtracting
the price from $6\log d$ and accounting for the three summands gives
\[
 \Lambda\ge g_*(r)\log d-3\log 3,\qquad
 g_*(r)=5-r-\sqrt{12-3(r-1)^2}>0 .
\]
Indeed, the difference of the squares under comparison is $4(2-r)^2$.
At $r=1.5$ the gap coefficient is about $0.145898$ and bounded $B/Q$
permits $\delta=g_*(1.5)/6\approx0.024316$. This is an asymptotic
estimate, with no claim of an optimal decay rate.

\pbreak
\section{A nonuniform example and a transfer principle}\label{sec:fidelity}
In this section we work over $\R$ or $\mathbb C$ with ordinary approximation.
For pair $j$, let $\pi_{ji}$ be a decreasing probability vector of finite
length, possibly varying with $d$. Replace the flat target by the unit tensor
\[
 T_d=\bigotimes_{j=1}^n\left(\sum_i\sqrt{\pi_{ji}}\,e_i\otimes e_i\right).
\]
Independently draw $I_j$ with these probabilities and suppose
$Z_d=(\log_d I_j)_j$ converges in distribution to $Z$ in $\R^n$,
with $Z_j>0$ almost surely. Let $F_d$ be the supremum of
$|\langle X,T_d\rangle|^2/\norm X_F^2$ over nonzero sums on $\Flow$ with
widths bounded by fixed $m_\sigma(d)=d^{a_\sigma+o(1)}$, $a_\sigma>0$.
The infimum squared error is $1-F_d$ by rescaling.

The next statement adapts the dyadic argument of Houlberg
\cite[Theorem 1]{houl} to prescribed cuts and separate budgets.
Let $\mathcal U$ be the union of the open boxes $\prod_j(0,v_j)$ such
that the flat problem of dimensions $\lceil d^{v_j}\rceil$ is feasible
at some exponents $b_\sigma<a_\sigma$ on every allowed cut. Let
$\mathcal D$ be the set of positive weight vectors admitting a simultaneous
strict directional obstruction at the budgets $a_\sigma$.

\begin{prop}[Transfer from flat targets]\label{prop:transfer}
With this notation,
\[
 \Pr(Z\in\mathcal U)\le\liminf F_d\le\limsup F_d
       \le 1-\Pr(Z\in\mathcal D).
\]
\end{prop}
\begin{proof}
Take a finite union of the defining boxes. Truncate to the corresponding
union of index sets $i_j\le\lceil d^{v_j}\rceil$ for all $j$. Each box
truncation can be made by scaling one endpoint per pair in a flat
decomposition. Intersections are restrictions. Inclusion--exclusion costs
a constant factor, absorbed by the strict slack on each cut. The resulting
fidelity is the retained mass. A countable subcover exists by second countability. The open-set
inequality followed by exhaustion by finite unions gives the lower bound.

For the upper bound, cover any compact $K\subset\mathcal D$ by finitely
many bounded open neighborhoods with closures inside the positive orthant.
Choose each so that one placement of unit directions has a fixed strict
margin throughout, by continuity. Write $O$ for their union. Group the
indices into dyadic bins $2^{\ell_j}\le i_j<2^{\ell_j+1}$ and keep aside
bins with $\ell/\log d\in O$. There are $O((\log d)^n)$ of them. On each
such bin pad to dimensions $2^{\ell_j}$. The ordinary correlation bound in
Section~\ref{sec:error} is at most $d^{-c}$ in absolute correlation for
some uniform $c>0$ by the finite cover.

\noindent
Normalize $\norm X_F=1$. Project onto the bin at both ends and transfer
the diagonal multipliers $\sqrt{\pi_{ji}}$ to one endpoint of $X$.
This preserves the rank bounds. Since $\pi_{ji}\le1/i$, the multiplier
norm is at most $2^{-\sum_j\ell_j/2}$, exactly canceling the norm of the
flat identity in the correlation estimate. Each such bin contributes at
most $d^{-c}$ to the pairing. Their total is $o(1)$. The remaining pairing
is at most the square root of the remaining mass. As
$\ell/\log d$ differs from $Z_d$ by $o(1)$, the limiting upper bound on
$F_d$ is at most $1-\Pr(Z\in O)$. Exhaust $\mathcal D$ by compact sets.
\end{proof}

\pbreak
\subsection{Two flat pairs and a harmonic spectrum}
Take the first two pairs uniform on $[d]$, and the third with
$\pi_{3i}=1/(iH_d)$ for $1\le i\le d$, where $H_m=\sum_{i=1}^m1/i$.
Then $Z=(1,1,U)$ with $U$ uniform on $[0,1]$, since
$H_{\lfloor d^u\rfloor}/H_d\to u$ for $0\le u\le1$.

Use the nested cut families in the table and the same exponent $r>0$
on each permitted cut. Write $[z]_0^1=\min(1,\max(0,z))$.
The middle column gives the least common exponent on a flat target with
weights $(1,1,u)$. The last column gives the limiting squared fidelity.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lcc@{}}
\toprule
Allowed cuts & Flat exponent $R(u)$ & $\lim F_d(r)$\\
\midrule
$B$ & $2+u$ & $[r-2]_0^1$\\
$B,C$ & $\sqrt{1+(1+u)^2}$ & $[\sqrt{(r^2-1)_+}-1]_0^1$\\
$B,C,D$ & $(u+\sqrt{u^2+8})/2$ & $[r-2/r]_0^1$\\
$A,B,C,D$ & $\sqrt{2+u^2}$ & $[\sqrt{(r^2-2)_+}]_0^1$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, $B,C$ group the first pair against the last two, of combined
weight $1+u$. The other rows use direct expansion, \eqref{eq:curve}
and orthogonal directions, respectively. If $r>R(u)$, a sufficiently small common dilation
of the three weights preserves strict slack. If $r<R(u)$ the corresponding
directional test gives a strict obstruction. The boundary has probability
zero. Proposition~\ref{prop:transfer} therefore gives $\Pr(R(U)<r)$,
which yields the formulas above by inversion.
\begin{center}
\includegraphics[width=.97\linewidth]{fidelity.pdf}\par
\small\emph{Figure 2.} Limiting squared fidelity as a function of $r$.
At $r=\sqrt3$ the four values are $0,\sqrt2-1,1/\sqrt3,1$, respectively.
\end{center}

\pbreak
\section{Relation to prior work and verification}
For $n=3$ unit pairs the least common exponents with one, two, three
or four distinct cuts are, respectively,
\[
 3,\qquad \sqrt5,\qquad 2,\qquad \sqrt3 .
\]
One cut gives an identity matrix up to a permutation. Two cuts group the
pairs into weights $1,2$ in \eqref{eq:arc}. The four-cut case is the
full partial-transpose rank result of Sra \cite{sra}. For fixed arity the
sum and the maximum of the widths differ by a bounded factor.
Our focus is the simultaneous assignment of individual exponents, including
vanishing summands. The setting is related to the restricted partition
rank of products of diagonal tensors \cite{peng}. Houlberg \cite{houl}
studies fidelity and cancellation for bipartite products under a common
rank budget. The cycle problem in \cite[Section 8.4]{zrl} has a different
incidence pattern.

The simultaneous geometric obstruction and the equilateral threshold
are already in \cite{ell}. The construction combines shifted crossing
\cite{euc,zrl} with grouped substitution \cite{sra,pok}. The quantitative
estimates apply Feng's entropy argument \cite{feng} to explicit price gaps.
No independent proof of the spectral or modular comparison theorems is
claimed here.

\phead{Verification scope.}
A separate Lean development checks the finite substitution and
fusion identities over a commutative semiring. It checks the mean-square
construction assuming the two-cut upper theorem. It also checks
Theorem~\ref{thm:four}, the omission statement \eqref{eq:curve} in
inequality form, and \eqref{eq:except} under two explicit inputs, crossing
sufficiency and the simultaneous direction obstruction. Equal first
dimensions are used in that file. Different dimensions of equal exponent
reduce to this case by padding to their maximum for the construction and
restricting to their minimum for the converse.

For products the files verify the profile construction and the scalar
max--min argument, with the geometric realization and the local inputs
stated as hypotheses. The formalization also checks the scalar inferences in Proposition~\ref{prop:finite}
from the comparison inequality. The cited theorems, the tensor-power
comparison itself and Proposition~\ref{prop:transfer} are outside that check. Finite checks use exact integer
identities and rational inequalities, separately from decimal illustrations.

\phead{Use of artificial intelligence.}
An OpenAI Codex assistant developed the formulations and arguments in this
draft from a research direction proposed by a human user. It searched the
literature, wrote the mathematical arguments, Lean files and numerical tests,
and drafted the manuscript. No human has yet checked and understood any part of this draft.

\pbreak

\end{document}